\documentclass[11pt,a4paper]{article}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\else
  \usepackage{fontspec}
  \XeTeXlinebreaklocale "zh"
\fi
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb F_2}
\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf 1}
\newcommand{\cost}{\kappa}
\newcommand{\Y}{\mathcal Y}

\newcommand{\spanof}{\operatorname{span}}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{Odd-Girth Thresholds and Isospectral Instability in Finite Spectral Recovery}
\author{Chunqing Liu \and Chuyu Liu}
\date{December 30, 2026}
\begin{document}
\maketitle
\begin{abstract}
For a finite elementary abelian two-group and a set of nonzero directions, consider recovery of the total spectral mass from subgroup averages of bounded depth. The shortest odd relation determines the first possible depth, but need not determine the optimal stability constant. Given odd girth \(g=2r+1\), the depth threshold is \(r+1\), the largest optimal recovery cost is \(2\cdot3^r-1\), and we give uniform lower bounds and exact minima \(5,35/3,163/7\) for \(g=3,5,7\). For \(g=9\) we give an explicit interval for the infimum, not an exact value. Our main separation result is a pair of thirteen-direction configurations of odd girth five, with identical Cayley adjacency spectra and relation-weight distributions, but optimal costs \(17\) and \(47/3\). A parity-tagged joining construction yields pairs with the same spectra and the same depth \(3+3n\), whose optimal costs have ratio at least \((81/77)^n\). Thus even exact adjacency spectra together with the recovery depth cannot bound the relative loss of stability uniformly. All constructions and bounds concern the specified finite observation model.
\end{abstract}

\section{The observation problem}\label{sec:model}
The distinction between recovering a quantity and recovering it stably is basic in inverse problems. We study a finite setting in which the first question admits a combinatorial answer. The second has a substantially finer dependence on the directions. In particular, the spectrum of the associated Cayley graph, even when supplemented by the recovery depth, misses an exponentially large relative difference in recovery costs.

Let \(G\) be a finite vector space over \(\F\), written additively, and let \(D\subseteq G\setminus\{0\}\). All group elements and directions in this paper are in such a space. We may replace \(G\) by the span of \(D\) when considering the recovery problem, but keep the stated ambient space when comparing adjacency spectra. For a nonempty list \(Q=(d_1,\ldots,d_j)\) of directions, define its reading at the origin by
\begin{equation}\label{eq:reading}
 \Y_Q(f)=2^{-j}\sum_{A\subseteq\{1,\ldots,j\}}
 f\left(\sum_{i\in A}d_i\right),\qquad f:G\to\R .
\end{equation}
The summation is over positions; repetitions and dependencies are allowed. Equivalently, \(\Y_Q(f)=\langle U_Q,f\rangle\) for the uniform probability \(U_Q\) on \(\spanof Q\). Thus an independent nonempty sublist spanning the same space has exactly the same reading. The corresponding averaging operator is \(A_Q f(x)=\Y_Q(f(x+\cdot))\). These operators commute, and concatenation of lists corresponds to composition.

\begin{definition}\label{def:cost}
A formula of depth at most \(k\) consists of real coefficients \(c_Q\) on finitely many nonempty lists of length at most \(k\). It is exact if \(\sum_Q c_QU_Q=\delta_0\). Its cost is \(\sum_Q|c_Q|\). Write \(\cost_k(D)\) for the infimum of exact costs, with value \(+\infty\) if no formula exists.
\end{definition}
We may consolidate repeated lists, as the triangle inequality cannot increase cost. There are finitely many lists at fixed depth. When the infimum is finite, it is attained: a minimizing sequence of coefficient vectors can be restricted to a closed bounded \(\ell^1\) ball, and its defining linear equations are closed. The elementary dual bound
\begin{equation}\label{eq:dualbound}
  |\Y_Q(h)|\le1\ \ (1\le|Q|\le k)
  \quad\Longrightarrow\quad \cost_k(D)\ge h(0).
\end{equation}
In fact equality holds with the maximum over such \(h\), by finite-dimensional linear programming duality (or duality for the quotient norm). We will construct both kinds of certificates explicitly.

\subsection{Spectral mass and errors}
Let \(\widehat G\) be the group of real characters \(G\to\{\pm1\}\). For a real function \(f(x)=\sum_{\chi\in\widehat G}w_\chi\chi(x)\), Fourier averaging gives
\begin{equation}\label{eq:spec}
 \Y_Q(f)=\sum_{\chi|_{\spanof Q}=1} w_\chi,\qquad
 f(0)=\sum_{\chi}w_\chi .
\end{equation}
In particular, the model applies to freely variable nonnegative Fourier masses. If every reading can be corrupted by an error of magnitude at most \(\epsilon\), then the optimum worst-case absolute error, allowing arbitrary reconstruction rules, is \(\epsilon\cost_k(D)\) whenever \(\cost_k(D)\) is finite. For the upper bound apply an optimal linear formula. For the lower bound use a maximizing \(h\) in \eqref{eq:dualbound} with Fourier coefficients \(v_\chi\). The two nonnegative mass vectors \(2\epsilon v_\chi^+\), \(2\epsilon v_\chi^-\) have readings whose differences have magnitude at most \(2\epsilon\). Their midpoint is compatible with both, while their totals differ by \(2\epsilon\cost_k(D)\). Any rule evaluated at this common data incurs at least \(\epsilon\cost_k(D)\) on one of the two inputs. This is the elementary scalar form of the relation between optimal recovery and linear norm minimization; see \cite{EttehadFoucart}.

\subsection{Context and scope}
The binary model is motivated by finite translation and averaging patterns in Gaussian localization and the spectral constructions of \cite{GLN,SAC}; it also arises directly from elementary harmonic analysis. For instance, conjugating a weighted correlation by \(f(t,x)=e^{t/2}\psi(t,x)\) gives
\[
 \int f(t,x)f(t+s,x+y)\,dt\,dx
 =e^{s/2}\int e^t\psi(t,x)\psi(t+s,x+y)\,dt\,dx ,
\]
whenever these integrals exist. Subgroup averaging retains exactly the characters trivial on the subgroup, as in \eqref{eq:spec}. Our stability statements use the freely variable finite masses of \eqref{eq:spec}. They do not assert that every such mass vector is realized by a specific geometric or arithmetic test function in a larger theory.

Subgroup averaging, binary-character diagonalization, and the connection with relation codes are classical; compare \cite{PistoneRogantin,GopalanVadhanZhou}. General \(\ell^1\) inclusion--exclusion optimization was studied in \cite{Goaoc}. The shortest-odd-relation threshold, balanced inclusion--exclusion cost, and attainment of that cost for a single odd circuit were already obtained or directly implied in the earlier working note C, \cite[\S\S~2(4), 3, 7.1]{WorkingC}; we supply their full elementary proofs and make no claim of novelty for the general duality principle. The contribution here is the exact finite separation and its unbounded amplification, together with explicit sharp small-girth minima and quantitative bounds in this particular depth-limited observation model. A classical graph-theoretic appearance of odd circuits and projective cubes is described in \cite{BeaudouNaserasrTardif}; the recovery norm studied here is a different invariant.

\section{The depth threshold and the upper endpoint}\label{sec:depth}
A relation of length \(m\) is a list of \(m\) directions summing to zero. Write \(g(D)\) for the least odd length of such a relation (the odd girth of the Cayley graph), and assume it is finite, \(g(D)=2r+1\), \(r\ge1\). A shortest odd relation has distinct elements, since cancelling a repeated pair would produce a shorter one. We write \(\cost(D)=\cost_{r+1}(D)\) at the first possible depth.

\begin{theorem}\label{thm:depth}
The readings of depth at most \(k\) determine \(f(0)\) for every real \(f\) if and only if \(k\ge r+1\). Moreover,
\begin{equation}\label{eq:max}
 \max_{G,D:\ g(D)=2r+1}\cost(D)=2\cdot3^r-1 .
\end{equation}
Every configuration with no nonempty distinct zero-sum list of length less than \(2r+1\) attains this maximum.
\end{theorem}
\begin{proof}
On the ball of radius \(r\), the parity of a word representing a point is well-defined: two representations of length at most \(r\) of opposite parity would give a shorter odd relation. Define \(h_r(x)=1\) if \(x\) has an even representation of length at most \(r\), and \(h_r(x)=-1\) otherwise. Thus for every subset of a list of length at most \(r\), \(h_r\) of its sum is \((-1)^{|A|}\). Every nonempty reading up to depth \(r\) vanishes on \(h_r\), whereas \(h_r(0)=1\). It cannot distinguish \(h_r\) from zero.

For a nonempty list \(Q\), write \(\sigma(Q)\) for its sum and use the following inclusion--exclusion identity (subsets again refer to positions):
\begin{equation}\label{eq:block}
 B_Q=\sum_{\varnothing\ne S\subseteq Q}
 (-1)^{|S|+1}2^{|S|-1}\Y_S,\qquad
 B_Q(f)=\frac{f(0)-(-1)^{|Q|}f(\sigma(Q))}{2}.
\end{equation}
Indeed the coefficient of a positional subset of size \(s\) after expansion cancels unless it is empty or all of \(Q\). The cost of \(B_Q\) is at most \((3^{|Q|}-1)/2\). Split a shortest odd relation into lists \(A,B\) of lengths \(r,r+1\). Their sums coincide and their lengths have opposite parity, so \(B_A+B_B=f(0)\). Its cost is at most \(2\cdot3^r-1\) and its depth at most \(r+1\). This proves the threshold and the upper bound.

For sharpness under the stronger distinct-relation hypothesis, assign to each point represented by a distinct subset \(S\) of size \(j\le r+1\) the value
\begin{equation}\label{eq:sharpdual}
 h(\sigma(S))=2\cdot3^r(-1)^j-(-3)^j .
\end{equation}
If two distinct such subsets have the same sum, their symmetric difference is a relation of length at least \(2r+1\). Their sizes are either equal or \(r,r+1\); in the latter case the displayed values coincide. Extend \(h\) arbitrarily to the other points. An independent nonempty query of size \(j\le r+1\) has reading \((-1)^{j+1}\), by the binomial theorem. Any query can be reduced to an independent one. Thus \eqref{eq:dualbound} gives equality at \(h(0)=2\cdot3^r-1\). To attain it for every \(r\), take in \(\F^{2r+1}\) the \(2r+1\) vectors equal to one in every coordinate except their own. The sum over a subset \(S\) at coordinate \(i\) is \(|S|+\one_{i\in S}\) modulo two. Hence the only nonempty distinct zero relation is the full set.
\end{proof}

\begin{proposition}\label{prop:quotient}
For every \(D\) of finite odd girth \(g\) there is a quotient \(G/H\) with the same odd girth, whose nonzero points are all endpoints of odd walks of length less than \(g\) in the projected directions. For any group homomorphism preserving nonzero directions, the recovery cost in the image is no greater at the same depth.
\end{proposition}
\begin{proof}
Let \(B\) be the set of endpoints of odd walks of length less than \(g\). Choose a subgroup \(H\) of maximal cardinality disjoint from \(B\); this is possible because \(0\notin B\). Odd walks project and lift, and the original length-\(g\) relation survives. If a nonzero quotient point \(y\) is not in the image of \(B\), the inverse image of \(\{0,y\}\) strictly enlarges \(H\) while still avoiding \(B\), a contradiction. In particular no direction projects to zero. For a general homomorphism as stated, pull back a test function on the image; its projected readings are precisely the original readings on the pullback. Every exact formula therefore descends with unchanged coefficients.
\end{proof}

\section{Lower bounds and the first three exact minima}\label{sec:min}
Unlike the maximum, the minimum at fixed odd girth is sensitive to short even relations. Define
\[
 C_g=\inf_{G,D:\ g(D)=g}\cost(D).
\]
The infimum ranges over all finite elementary abelian two-groups and admissible direction sets, not over a single graph or just the circuit construction.

\begin{theorem}\label{thm:lower}
For \(g(D)=2r+1\), one has
\begin{equation}\label{eq:paritylower}
 \cost(D)\ge 2^{r+1}-(-1)^r .
\end{equation}
Writing \(M=2^r\), the following stronger bounds hold:
\begin{equation}\label{eq:radiuslower}
 \cost(D)\ge
 \begin{cases}
 2M+3+\dfrac{2}{M-1},&r\text{ even},\ r\ge2,\\[4pt]
 2M+1+\dfrac{2M}{M-1}+\dfrac{2M}{M-r-1},&r\text{ odd},\ r\ge3 .
 \end{cases}
\end{equation}
\end{theorem}
\begin{proof}
Use the parity function \(h_r\) of the proof of Theorem \ref{thm:depth}. For an independent query of size \(j\le r\) its reading is zero; at \(J=r+1\) it is
\begin{equation}\label{eq:paritytop}
 \Y_Q(h_r)=2^{-J}\bigl(h_r(\sigma(Q))-(-1)^J\bigr).
\end{equation}
Thus \(2M h_r-(-1)^r\) has all its permitted readings of magnitude at most one, and gives \eqref{eq:paritylower}. If \(r\) is even, the improved witness
\[
 2M h_r-1-\frac2{M-1}+\frac{4M}{M-1}\delta_0 .
\]
At a query of rank \(1\le j\le r\) its reading is \(-1-2/(M-1)+4M2^{-j}/(M-1)\), decreasing from \(1\) to a number greater than \(-1\). At rank \(J\), equation \eqref{eq:paritytop} gives exactly \(h_r(\sigma(Q))\). Its value at zero is the first expression in \eqref{eq:radiuslower}.

Suppose \(r\ge3\) is odd. Put \(J=r+1\), \(A=4M/(M-1)\), \(B=4M/(M-J)\), and \(a=1+(B-A)/2\). Use the witness
\[
  2M h_r+a+A\delta_0-B\one_D .
\]
If \(H\) is the span of a query of rank \(j\), put \(N=|D\cap H|\). Then \(j\le N\le2^{j-1}\): translation by any member of \(D\cap H\) sends that set into its complement, since there is no relation of length three. Consequently
\[
 -1=a+\frac{A}{2^J}-\frac B2
 \le q_j(N):=a+\frac{A-BN}{2^j}\le1 .
\]
For the last inequality it suffices to check \(N=j\). At \(j=1,J\) equality holds, and \(q_j(j)\) increases for \(2\le j\le J\), since \(B(j-1)>A\). For \(j<J\) this proves the desired bound on the witness. When \(j=J\), its additional parity contribution is \(h_r(\sigma(Q))-1\) by \eqref{eq:paritytop}. If there is no short even representation of the total sum then \(h_r=-1\) there and \(N=J\): an extra direction would be the sum of an odd number of at least three basis directions (an even number would give a prohibited odd relation of length at most \(J+1<2r+1\)); replacing that subset by the extra direction gives a short even representation. Thus in this case the reading is \(1-2=-1\). Otherwise the parity contribution is zero. Evaluating the witness at zero yields the second expression of \eqref{eq:radiuslower}.
\end{proof}

\begin{theorem}\label{thm:minima}
 \[
   C_3=5,\qquad C_5=\frac{35}3,\qquad C_7=\frac{163}7.
 \]
 All three infima are attained.
\end{theorem}
\begin{proof}
The lower bounds are Theorems \ref{thm:depth} and \ref{thm:lower}; for \(g=3\) the upper and lower bounds coincide. We give exact attaining constructions for the remaining two cases. Throughout, encode a word \(x\in\F^m\) by \(\sum_{i=0}^{m-1}2^i x_i\), and let \(D(m,b)\) be all words having exactly \(b\) zero coordinates. Any odd sum of \(j\) such words is nonzero when \(jb<m\), by examining a coordinate outside the union of their zero sets.

For \(g=5\), take \(D(11,3)\). The five words
\[
 2040,\ 2022,\ 1950,\ 1662,\ 510
\]
sum to zero. Average each of the following three readings over all coordinate permutations:
\begin{center}
\begin{tabular}{r l rrr}
\toprule
$c$ & $Q$ & \multicolumn{3}{c}{number of subset sums with \(z\) zeros}\\
 & & $z=3$ & $z=7$ & $z=11$\\ \midrule
$7/3$ & $2040$ & 1&0&1\\
$-16/3$ & $2040,2022,2005$ &4&3&1\\
$4$ & $2040,2022,1950$ &3&4&1\\ \bottomrule
\end{tabular}
\end{center}
The entries are obtained by taking all subset sums. After the normalization \(2^{-|Q|}\) the weighted column totals are \(0,0,1\), respectively. The coordinate-permutation group is transitive on every zero-count layer; hence the averaged combination is exactly evaluation at zero. Its cost is \(35/3\).

For \(g=7\), take \(D(27,5)\). A seven-term relation consists of the decimal masks
\[
 \begin{gathered}
134217696,\ 134217680,\ 134217648,\ 134213759,\\
134090751,\ 130154495,\ 4194303 .
\end{gathered}
\]
For both this construction and the later construction of girth nine, we use an identical verification rule. Given representatives \(Q_i\) and integer weights \(a_i\), let \(N_{i,z}\) be the number of positional subsets whose sum has precisely \(z\) zero coordinates. With denominator \(L>0\), the coefficients of the averaged readings are \(a_i2^{|Q_i|}/L\). The formula is exact if the integer identities
\begin{equation}\label{eq:hist}
 \sum_i a_i N_{i,z}=L\,\one_{z=m}
 \qquad (0\le z\le m)
\end{equation}
hold, by layer transitivity. The following table (hexadecimal masks; leading zeroes immaterial) satisfies \eqref{eq:hist} with \(m=27,\ L=112\).
\begingroup\small
\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}r r >{\raggedright\arraybackslash}p{0.60\textwidth}@{}}
\toprule $i$ & $a_i$ & $Q_i$ (\texttt{hex}) \\ \midrule\endhead
1 & $120$ & \texttt{7ffffe0} \\
2 & $-22$ & \texttt{7ffff1c 7fffcab 7fffc67 7fffc1f} \\
3 & $30$ & \texttt{7fff8fc 7fff8f3 7fff8cf 7fff83f} \\
4 & $20$ & \texttt{7ffdff0 7ffdf0f 7ffc2ff 7ffc1ff} \\
5 & $16$ & \texttt{7fffbf0 7ffe78f 7ff9c7f 7ff83ff} \\
6 & $4$ & \texttt{7fff6dc 7fff5b3 7fff38f 7fff07f} \\
7 & $-28$ & \texttt{7fff7f0 7ffcf8f 7ffc67f 7ffc1ff} \\
8 & $-14$ & \texttt{7fffef0 7fff1cf 7fff0bf 7fff07f} \\
9 & $-12$ & \texttt{7ffffe0 7ffc79f 7ffc67f 7ffc1ff} \\
10 & $-2$ & \texttt{7ffffe0 7fff0df 7fff0bf 7fff07f} \\
\bottomrule
\end{longtable}
\endgroup

For clarity, the check in \eqref{eq:hist} requires only the two subsets of the first representative and the sixteen subsets of each remaining representative; for each, start with mask zero, successively xor each direction into all existing subset masks, and count zero coordinates. The integer sums of all columns are zero except for \(z=27\), which gives \(112\). The cost bound \(\sum_i |a_i|2^{|Q_i|}/112=163/7\) is exact by the lower bound.
\end{proof}

\begin{remark}\label{rem:signs}
Equality also constrains optimal formulas. In the no-short-relation class of Theorem \ref{thm:depth}, \eqref{eq:sharpdual} forces positive coefficients at odd ranks and negative coefficients at even ranks (zero coefficients allowed). For \(g=5\), combine the even-radius witness with the witness taking \(35,-29,19\) on zero, directions, and all other points, divided by \(3\). Its readings on ranks one and two are \(1,-1/3\); at rank three they are \(-1\) if the total lies in \(D\), \(1\) otherwise. Simultaneous saturation leaves only rank-one positives, rank-three positives whose total has a short even representation, and rank-three negatives whose total is a direction. Constants, the zero atom, and the cost give the sums \(7/3,4,-16/3\) in these three classes. In particular saturation is a necessary and sufficient sign test for an already exact formula, not a claim that arbitrary query choices realize the endpoint.
\end{remark}

\section{The finite isospectral separation}\label{sec:pair}
Write elements of \(\F^8\) as decimal masks as in Section \ref{sec:min}. We use the following two sets of thirteen distinct directions:
\begin{equation}\label{eq:pair}
\begin{split}
D_0={}&\{1,2,4,7,8,16,32,64,128,180,198,174,247\},\\
D_1={}&\{1,2,4,7,8,16,32,64,128,179,249,165,43\}.
\end{split}
\end{equation}

\begin{theorem}\label{thm:pair}
Both sets have odd girth five and least recovery depth three. Their Cayley adjacency spectra, with multiplicities, and their binary relation-weight distributions coincide. Nevertheless,
\[
    \cost_3(D_0)=17,\qquad \cost_3(D_1)=47/3.
\]
\end{theorem}
\begin{proof}
For a direction list \(d_1,\ldots,d_m\), let the polynomial \(R_i(x;t)\) count all subsets of its first \(i\) positions having sum \(x\), weighted by \(t^{|S|}\). It obeys the exact recurrence
\begin{equation}\label{eq:relrec}
 R_0(x;t)=\delta_0(x),\qquad
 R_i(x;t)=R_{i-1}(x;t)+tR_{i-1}(x+d_i;t).
\end{equation}
Using the two explicit lists in \eqref{eq:pair}, the nonzero coefficients of \(R_{13}(0;t)\) are the same:
\[
 1+t^4+8t^5+7t^6+4t^7+6t^8+4t^9+t^{10}.
\]
There is in particular no shorter odd relation; a repeated pair could be cancelled. Thus the girth is five. By Theorem \ref{thm:depth} the recovery depth is three.

The adjacency operator is \(T_D f(x)=\sum_{d\in D}f(x+d)\), and its character eigenvalues are \(\lambda_a=\sum_{d\in D}(-1)^{a\cdot d}\), \(a\in\F^8\). Summing these thirteen signs for each of the \(256\) masks gives the following distribution for either set:
\begin{center}
\small
\begin{tabular}{r|rrrrrrrrrrr}
\toprule
$\lambda$&$-9$&$-7$&$-5$&$-3$&$-1$&1&3&5&7&9&13\\
\midrule
Multiplicity&2&11&26&35&46&60&46&20&8&1&1\\\bottomrule
\end{tabular}
\end{center}
Alternatively the multiplicities follow from the common weight enumerator using the binary dual weight transform. These checks involve only the displayed masks, and can be reproduced by the recurrence \eqref{eq:relrec} and the sign formula; no spectral approximation is used.

For \(D_0\), consider the linear map \(\F^8\to\F^4\) with coordinates (from high bit to low bit)
\begin{equation}\label{eq:projection}
 x\longmapsto
 (x_7,\ x_4+x_6+x_7,\ x_1+x_5+x_7,\ x_0+x_2+x_3+x_7).
\end{equation}
Its direction image is exactly \(\{1,2,4,8,15\}\), a five-term circuit with no shorter nonempty distinct relation. By Proposition \ref{prop:quotient} and Theorem \ref{thm:depth}, \(\cost_3(D_0)\ge17\); the balanced formula gives the reverse inequality.

For \(D_1\), the following finite primal certificate consists of query lists \(S\) and coefficients \(c\); the table gives \(3c\).
\begin{center}\small
\begin{tabular}{@{}rl@{\qquad\qquad}rl@{}}
\toprule $3c$ & $S$ & $3c$ & $S$\\\midrule
$1$ & $1$ & $4$ & $32,128,165$\\
$1$ & $2$ & $1$ & $16$\\
$1$ & $4$ & $1$ & $179$\\
$1$ & $7$ & $-2$ & $16,179$\\
$-1$ & $1,2,4$ & $-2$ & $16,165$\\
$-1$ & $1,2,7$ & $-2$ & $179,165$\\
$-1$ & $1,4,7$ & $4$ & $16,179,165$\\
$-1$ & $2,4,7$ & $1$ & $8$\\
$2$ & $32$ & $1$ & $43$\\
$1$ & $128$ & $-2$ & $8,32$\\
$2$ & $165$ & $-2$ & $8,43$\\
$-2$ & $32,128$ & $-2$ & $32,43$\\
$-2$ & $32,165$ & $4$ & $8,32,43$\\
$-2$ & $128,165$ &  & \\
\bottomrule
\end{tabular}
\end{center}

To verify this certificate, initialize an integer array \(W(x)=0\) for \(0\le x<256\). For every row with value \(b=3c\), and each of its \(2^{|S|}\) subset sums \(x\) with multiplicity, add \(b2^{3-|S|}\) to \(W(x)\). The resulting array is \(W(0)=24\), \(W(x)=0\) for \(x\ne0\), and \(\sum |b|=47\). This is precisely the pointwise identity for an exact formula of cost \(47/3\).

The matching dual certificate has integer numerator \(Z\) with \(Z(0)=47\). For \(x\ne0\), set \(Z(x)=-41\) if bit \(x\) is set in the following hexadecimal integer (join the four lines in order):
\begin{center}
\ttfamily 0200000000000000\\
0008002000000001\\
0000000000000001\\
0000080100010196
\end{center}
Otherwise put \(Z(x)=31\) for \(x\in\{3,5,6\}\), and \(Z(x)=23\) elsewhere. For every distinct nonempty subset \(S\subseteq D_1\) of size at most three, one obtains
\begin{equation}\label{eq:basecheck}
 \left|\sum_{A\subseteq S} Z(\sigma(A))\right|\le3\cdot2^{|S|}.
\end{equation}
This finite check requires \(13+78+286=377\) subsets; the left-hand sums are obtained by the same xor-subset recursion used in \eqref{eq:hist}. Every reading reduces to one of these. The witness \(Z/3\) satisfies \eqref{eq:dualbound}, proving the lower bound \(47/3\).
\end{proof}

\section{Unbounded separation via a parity-tagged join}\label{sec:join}
\begin{theorem}\label{thm:unbounded}
For every \(n\ge0\), there exist two finite binary direction configurations \(P_{0,n},P_{1,n}\) with identical Cayley adjacency spectra, the same odd girth \(5+6n\), and the same minimum depth \(3+3n\), such that
\begin{align}
 \cost(P_{0,n})&=18\cdot27^n-1,\label{eq:high}\\
 \cost(P_{1,n})&\le\frac{50}3\left(\frac{77}3\right)^n-1,\label{eq:low}\\
 \frac{\cost(P_{0,n})}{\cost(P_{1,n})}&\ge(81/77)^n .
 \label{eq:ratio}
\end{align}
Consequently no uniform constant can control relative optimal recovery costs using just equality of spectra and equality of the least recovery depth.
\end{theorem}
Here is the mechanism: two independent parity coordinates couple two direction sets by a single bridging direction. This maintains spectral equality and increases odd girth additively, while a small residual of a transferred recovery formula can be repaired at bounded extra cost.

\begin{definition}\label{def:join}
Given direction sets \(E\subset U\setminus\{0\}\), \(F\subset V\setminus\{0\}\), their join \(E*F\) is the direction set in \(U\oplus V\oplus\F^2\) consisting of
\[
  \ell(a)=(a,0,1,0)\ (a\in E),\qquad
  \rho(b)=(0,b,0,1)\ (b\in F),\qquad
  w=(0,0,1,1).
\]
\end{definition}
\begin{lemma}\label{lem:join}
For finite odd girths \(g(E),g(F)\), the join has odd girth \(g(E)+g(F)+1\). If \(E\) and \(E'\) have the same adjacency spectrum with multiplicities, as do \(F\) and \(F'\), then \(E*F\) and \(E'*F'\) have the same spectrum.
\end{lemma}
\begin{proof}
An odd zero walk using \(i,j,k\) directions from the left, right, and bridge classes satisfies \(i+k\equiv j+k\equiv0\pmod2\) and \(i+j+k\equiv1\pmod2\). Hence all three counts are odd, forcing \(i\ge g(E),j\ge g(F),k\ge1\). Conversely the two shortest odd relations and a single bridge sum to zero. For the spectrum, a character specified by \((\alpha,\beta,s,t)\) has eigenvalue
\[
 (-1)^s\lambda_\alpha(E)+(-1)^t\lambda_\beta(F)+(-1)^{s+t}.
\]
This proves both assertions, including multiplicities.
\end{proof}

\begin{lemma}\label{lem:stag}
If \(E\) admits a formula of depth \(k\) and cost \(z\), then \(E*D_1\) admits a formula of depth \(k+3\) and cost at most \((z+1)(77/3)-1\).
\end{lemma}
\begin{proof}
Use the certificate in Section \ref{sec:pair} with every direction \(b\) replaced by \(\rho(b)\). Put \(X=\{3,5,6\}\subset V=\F^8\). Expansion of exactly the same twenty-seven rows now gives the functional
\begin{equation}\label{eq:res}
 P(f)=f(0)-\frac16\sum_{x\in X}
    \bigl(f(0,x,0,0)-f(0,x,0,1)\bigr).
\end{equation}
This identity can be checked exactly as for \(W\) above, now accumulating a subset into the pair (xor of the selected masks, parity of their number). The integer weights at scale \(24\) are \(24\) at \((0,0)\), \(-4\) at \((x,0)\), \(4\) at \((x,1)\) for \(x\in X\), and zero elsewhere. The cost of \(P\) is at most \(47/3\).

Each \(x\in X\) is the sum of two of the directions \(1,2,4\) in \(D_1\). For the corresponding tagged right directions \(a,b\) the identity
\begin{equation}\label{eq:connect}
 4\Y_{a,b,w}-2\Y_{a,w}-2\Y_{b,w}+\Y_w
 =\tfrac12(f(a+b)+f(a+b+w))
\end{equation}
holds as a functional of \(f\); it is obtained by expanding the eight subset sums. It has depth three and cost at most nine. Averaging these three connector formulas and adding to \(P\) gives a proxy \(T\):
\begin{equation}\label{eq:proxy}
 T(f)=f(0)+\frac16\sum_{x\in X}
             \bigl(f(0,x,0,1)+f(0,x,1,1)\bigr).
\end{equation}
Thus \(T\) admits a depth-three formula of cost \(B\le74/3\), without dependence on \(E\). Let an exact left formula be \(\sum_i c_i\Y_{S_i}\), with cost \(z\). Put \(A_i=A_{\ell(S_i)}\). For any \(f\) on the joined space, define the function on \(U\)
\[
 p_f(u)=\tfrac16\sum_{x\in X}
           \bigl(f(u,x,0,1)+f(u,x,1,1)\bigr).
\]
Averaging the two first-tag values makes a left shift act just by addition of the original left direction on \(u\). Consequently \(T(A_i f)-(A_i f)(0)=\Y_{S_i}(p_f)\). Exactness of the left formula implies
\[
 \sum_i c_i\bigl(T(A_i f)-(A_i f)(0)\bigr)
   =p_f(0)=T(f)-f(0).
\]
The combination \(T(f)+\sum_i c_i(A_i f)(0)-\sum_i c_iT(A_i f)\) is therefore exact. Composition in its last term is concatenation of queries. Its depth is at most \(k+3\), and its cost at most \(B+z+Bz=(z+1)(B+1)-1\), as asserted.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:unbounded}]
Starting with \(P_{b,0}=D_b\), set \(P_{b,n+1}=P_{b,n}*D_b\) for \(b=0,1\). Lemma \ref{lem:join} and Theorem \ref{thm:pair} give the equal spectra and odd girth; Theorem \ref{thm:depth} gives the depth. Lemma \ref{lem:stag}, applied repeatedly to the second family with base cost \(47/3\), gives \eqref{eq:low}.

For the first family, the map \eqref{eq:projection} and a linear identification of its circuit with the five all-one-except-one words show that \(D_0\) maps onto a length-five circuit. If two sets map respectively onto all-one-except-one circuits via \(L:U\to\F^p\), \(R:V\to\F^q\), the joined set maps onto a circuit of length \(p+q+1\) by the linear map
\[
 (u,v,s,t)\longmapsto
 (L(u)+t\one_p,\ R(v)+s\one_q,\ s+t).
\]
Indeed the image of a left direction has its unique zero in the first block, that of a right direction in the second block, and that of the bridge in the last coordinate. Induction, the cost descent of Proposition \ref{prop:quotient}, and the sharp circuit bound give \eqref{eq:high}; the universal upper bound is equal to it. Finally \((18\cdot27^n-1)/((50/3)(77/3)^n-1)\ge(81/77)^n\), since \(18>(50/3)\) and \((81/77)^n\ge1\).
\end{proof}

\begin{remark}\label{rem:scope}
The two configurations at each stage have equal spectra and depths, but the shared girth and depth grow with \(n\). The theorem does not state an unbounded ratio at one fixed odd girth. Indeed Theorems \ref{thm:depth} and \ref{thm:lower} give finite universal bounds at each fixed girth. The separation shows that two familiar discrete invariants can agree exactly while stability distinguishes the two families by an arbitrarily large factor.
\end{remark}

\section{A quantitative interval for odd girth nine}\label{sec:nine}
\begin{theorem}\label{thm:nine}
\[
 \frac{7333}{165}\le C_9\le
 \frac{61565491091701}{1267900656825}
 \quad(44.4424\ldots\le C_9\le48.5570\ldots).
\]
The lower bound holds for every configuration of girth nine. The upper bound is the cost of a particular exact formula in a finite configuration, not a universal upper bound for every such configuration, and is not asserted to be its optimum.
\end{theorem}
\begin{proof}
For the lower bound, define the integer potential \(Z\) by its graph-distance layers from zero (infinite distance is included in the last layer):
\[
\begin{array}{c|rrrrr}
 \text{Distance}&0&1&2&3&\ge4\\ \hline
 Z&7333&-7003&6629&-6043&4517 .
\end{array}
\]
It suffices to bound the unnormalized query sum by \(165\cdot2^j\) in absolute value for independent queries of rank \(1\le j\le5\). Zero, singleton and pair subset sums are at distances \(0,1,2\) respectively. A triple sum is at distance either one or three (no smaller even representation, since that would give an odd relation of length less than nine). A quadruple sum is at distance two or four. At rank five the full sum has distance one, three or five, by the same prohibition of short odd relations. Write \(t\) for the number of triple sums which are directions and \(u\) for the number of quadruple sums with distance two. The triple-to-quadruple incidence implies \(t\le4u\) at rank four, \(t\le2u\) at rank five: every quadruple containing a short triple has a sum representable by two directions, and at rank five each triple belongs to two quadruples. If \(v\) is the potential of the full five-term sum, \(v=-7003\) forces \(u=5\), while \(v=4517\) forces \(u=0\) (otherwise the total sum has a representation by three directions). The rank-five integer sum is therefore
\begin{equation}\label{eq:five}
 \begin{split}
 7333+5(-7003)+10(6629)+10(-6043)
       -960t+5(4517)+2112u+v.
 \end{split}
\end{equation}
In lower ranks the sums are \(330,-44,168-960t\), and, for rank four, \(7333+4(-7003)+6(6629)+4(-6043)+4517-960t+2112u\). Checking \(0\le t\le\binom j3\), \(0\le u\le\binom j4\) with the listed restrictions gives the enclosing integer intervals
\[
\begin{array}{c|rrrrr}
 j&1&2&3&4&5\\ \hline
 \text{Minimum}&330&-44&-792&-2288&-5280\\
 \text{Maximum}&330&-44&168&1552&5280
\end{array}
\]
(rank five uses the three cases for \(v\)). Each interval lies in \([-165\cdot2^j,165\cdot2^j]\). Thus \(Z/165\) is a dual witness with value \(7333/165\).

For the upper bound use the set \(D(72,10)\) of words having ten zeros. Its odd girth is nine: at most seven words have fewer than \(72\) zero positions in union, and a length-nine relation consists of the following masks in hexadecimal:
\begin{center}\small\ttfamily
fffffffffffffffc00\quad fffffffffffffe03f8\\
ffffffffffff01fff8\quad ffffffffff00fffffc\\
ffffffff00fffffffc\quad ffffff00fffffffffc\\
ffff00fffffffffffc\quad ff00fffffffffffffc\\
00fffffffffffffffc
\end{center}
The representatives in the next table satisfy the same exact layer balance \eqref{eq:hist} with \(m=72\) and \(L=20286410509200\). In precisely the notation of that identity, these are twenty-eight orbit representatives, not twenty-eight individual readings.
\begingroup\small
\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}r r >{\raggedright\arraybackslash}p{0.60\textwidth}@{}}
\toprule $i$ & $a_i$ & $Q_i$ (\texttt{hex}) \\ \midrule\endhead
1 & $-325645814640$ & \texttt{ffffffffffc00fffff ffffffff803ffffffe}\newline\texttt{fffffe007fffffffff fff801ffffffffffff}\newline\texttt{e007ffffffffffffff} \\
2 & $-349583419440$ & \texttt{ffffffffffe00ffffe ffffffff801fffffff}\newline\texttt{ffffff007ffffffffe fffe00fffffffffffe}\newline\texttt{fc01fffffffffffffe} \\
3 & $162334918960$ & \texttt{fffffffffff80fff7c ffffffffff07ffff94}\newline\texttt{ffffffff80ffffffec ffffffe07fffffffe8}\newline\texttt{fffff01fffffffffec} \\
4 & $3244925730540$ & \texttt{fffffffffff80fffe5 fffffffffc07ffffec}\newline\texttt{ffffffff03ffffffe8 ffffffc0ffffffffe4}\newline\texttt{ffffe03fffffffffe5} \\
5 & $-1472638292560$ & \texttt{fffffffffffffaaaaa fffffffffffff9a665}\newline\texttt{fffffffffffffa6a56 fffffffffffff99556}\newline\texttt{fffffffffffff55555} \\
6 & $20962624192840$ & \texttt{fffffffffffffffc00} \\
7 & $620817009340$ & \texttt{fffffffffffe0fffc4 ffffffffff83ffffc1}\newline\texttt{fffffffff87fffffc0 fffffffc07ffffffe6}\newline\texttt{fffffe03ffffffffe3} \\
8 & $-614221061744$ & \texttt{fffffffffffe0fff2c ffffffffff81ffffaa}\newline\texttt{fffffffff07fffff98 fffffffc0fffffffe8}\newline\texttt{ffffff83ffffffffa1} \\
9 & $-1980405109620$ & \texttt{fffffffffffe0fff83 ffffffffffc1ffff0b}\newline\texttt{fffffffff03fffffc9 fffffff00fffffffbe}\newline\texttt{ffffff0fffffffff81} \\
10 & $-582167379230$ & \texttt{fffffffffffe0fff83 ffffffffffc1ffff0b}\newline\texttt{fffffffff03fffff4b fffffff00fffffffbe}\newline\texttt{ffffff0fffffffff81} \\
11 & $2216957478120$ & \texttt{ffffffffffe00ffffd fffffffff83fffffe0}\newline\texttt{ffffffff07ffffffe0 ffffffe0ffffffffe0}\newline\texttt{ffffc01ffffffffffd} \\
12 & $1628229073200$ & \texttt{ffffffffffff0fff41 ffffffffffe0fffe53}\newline\texttt{fffffffffc1ffffe4b ffffffff83ffffff43}\newline\texttt{fffffff87ffffffe1a} \\
13 & $1640863760080$ & \texttt{ffffffffffff0ff9b4 fffffffffff8fffd28}\newline\texttt{ffffffffffc7fffd18 fffffffffe3ffffc38}\newline\texttt{ffffffff81fffffdbc} \\
14 & $753538281025$ & \texttt{ffffffffffff0ffd34 fffffffffff8fffd28}\newline\texttt{ffffffffffc7fffd18 fffffffffe3ffffc38}\newline\texttt{ffffffff83fffffd3c} \\
15 & $-944776329850$ & \texttt{ffffffffffff0fff24 fffffffffff0fffe94}\newline\texttt{ffffffffff0fffff50 ffffffffe0ffffff94}\newline\texttt{ffffffe01fffffff9f} \\
16 & $349583419440$ & \texttt{ffffffffffe00ffffd fffffffff07fffffe0}\newline\texttt{ffffffff07ffffffe0 ffffffe1f7ffffffe0}\newline\texttt{ffffc01ffffffffffd} \\
17 & $1818070190660$ & \texttt{ffffffffffc00fffff ffffffeff07fffffc5}\newline\texttt{fffffff00ffffffffa fffffc0fffffffffc5}\newline\texttt{ffff07efffffffffc5} \\
18 & $-2078426836700$ & \texttt{ffffffdffffe0fff8e ffffffffff81fffee3}\newline\texttt{ffffffffc07fffffae ffffffe03fffffffbc}\newline\texttt{ffffff1ffffffffe84} \\
19 & $-72397948900$ & \texttt{ffffffffffff0ffea4 fffffffffff0fffd94}\newline\texttt{ffffffffff0fffff50 ffffffffe0ffffff94}\newline\texttt{ffffffe01fffffff9f} \\
20 & $-924694360700$ & \texttt{fffffffffffe0fff0e ffffffffff81fffee3}\newline\texttt{ffffffdfc0ffffffae ffffffe03fffffffbc}\newline\texttt{ffffff1ffefffffe0e} \\
21 & $-1774772081460$ & \texttt{fffffffffffe0fff0e ffffffffff81fffde3}\newline\texttt{ffffffdfc0ffffffae ffffffe03fffffffbc}\newline\texttt{ffffff1fbffffffe8c} \\
22 & $-683989929800$ & \texttt{fffffffffffe0fff0e ffffffffff81fffee3}\newline\texttt{ffffffdfc0ffffffae ffffffe03fffffffbc}\newline\texttt{ffffff1f3ffffffeac} \\
23 & $777516668420$ & \texttt{ffffffffffe00ffffd ffffffffe0ffffffe0}\newline\texttt{ffffffff07ffffffe0 ffffffe3e7ffffffe0}\newline\texttt{ffffc01ffffffffffd} \\
24 & $-125684959680$ & \texttt{fffffffffffffaaaa6 fffffffffffff5665a}\newline\texttt{fffffffffffff6aa5a fffffffffffffa99a5}\newline\texttt{fffffffffffff99999} \\
25 & $1185347395294$ & \texttt{ffffffffffff0ffd34 fffffffffff8fff92c}\newline\texttt{ffffffffffc7fff51c fffffffffe3ffffc38}\newline\texttt{ffffffff83fffffd3c} \\
26 & $-2657989327515$ & \texttt{ffffffffffff0ffd54 fffffffffff0ffff14}\newline\texttt{ffffffffff0fffff50 ffffffffe1ffffff14}\newline\texttt{ffffffe01ffffffeef} \\
27 & $-129832882900$ & \texttt{ffffffffffff0fff14 fffffffffff0ffff14}\newline\texttt{ffffffffff0fffff14 ffffffffe1ffffff14}\newline\texttt{ffffffe01ffffffeef} \\
28 & $-357171873980$ & \texttt{ffffffffffff0ffd54 fffffffffdf1ffff14}\newline\texttt{ffffffffff0fffff50 ffffffffe1ffffff14}\newline\texttt{ffffffe01ffffffeef} \\
\bottomrule
\end{longtable}
\endgroup

Every listed direction has ten zero coordinates; the table consists of one singleton and twenty-seven five-element lists. Count their positional subset sums by the recurrence used in Section \ref{sec:min}. The \(73\) weighted integer layer totals vanish except at \(z=72\), where the total is \(L\). Formula \eqref{eq:hist} yields an exact formula with cost at most
\[
 \frac1L\sum_i |a_i|2^{|Q_i|}
    =\frac{61565491091701}{1267900656825}.
\]
This completes the interval.
\end{proof}
\begin{remark}\label{rem:nine}
The maximum at girth nine is \(161\), by Theorem \ref{thm:depth}. It must not be confused with \(C_9\), the infimum appearing here. Whether \(C_9\) equals the displayed lower endpoint, and whether an extremizing finite configuration exists, are not settled by this interval.
\end{remark}

\subsection{The lower endpoint as a residual problem}
The lower endpoint has an equivalent formulation which separates the combinatorial incidence problem from arbitrary coefficient minimization. Fix \(K=7333/165\). Call a signed linear combination of permissible readings \emph{calibrated} if, for every coefficient \(c_Q\),
\[
   c_Q\Y_Q(Z)=165|c_Q|,
\]
where \(Z\) is the five-layer potential in the proof of Theorem \ref{thm:nine}. Such a combination need not be exact. Write
\[
 e(c)=\left\|\delta_0-\sum_Q c_QU_Q\right\|_1,\qquad
 E=\inf_{G,D:\ g(D)=9,\ c\ {\rm calibrated}} e(c).
\]
\begin{proposition}\label{prop:residual}
 \[
       K+\frac{2}{165} E\ \le\ C_9\
                   \le K+(403+K)E .
 \]
In particular \(C_9=K\) if and only if \(E=0\). The value \(K\) is attained by an exact formula if and only if some calibrated combination in a finite configuration has zero residual. These are distinct conditions: an infimum need not be attained across configurations of varying dimension.
\end{proposition}
\begin{proof}
All five numerator values in \(Z\) are congruent to \(37\) modulo \(64\). Thus for every query of length at most five the average \(\Y_Q(Z)\) is an odd integer, since the denominator divides \(32\). Take an exact formula with cost \(z\). Its total nonnegative calibration deficit is
\[
 \sum_Q\bigl(165|c_Q|-c_Q\Y_Q(Z)\bigr)=165(z-K).
\]
Every nonzero coefficient failing calibration contributes at least \(2|c_Q|\) to this sum. Drop these coefficients. Since \(\|U_Q\|_1=1\), the residual of the retained calibrated combination is at most \(165(z-K)/2\). This proves the lower comparison after taking infima.

Conversely, suppose a calibrated combination has cost \(b=\sum_Q|c_Q|\) and residual \(e\). Pairing with \(Z\) gives \(|7333-165b|\le7333e\), hence \(b\le K(1+e)\). The residual is supported on zero and on sums of at most five directions. Every such point can be evaluated at depth five with cost at most \(403\): evaluation at zero costs at most \(161\) by Theorem \ref{thm:depth}; if \(x=\sigma(Q)\ne0\), use \eqref{eq:block} to express \(f(x)=(-1)^{|Q|}(f(0)-2B_Q(f))\), at cost at most \(161+3^{|Q|}-1\le403\). Add the weighted evaluation of every residual atom, at total extra cost at most \(403 e\). The repaired combination is exact, with cost at most \(K+(403+K)e\). This gives the upper comparison and the two equivalences.
\end{proof}

\section{Conclusion and questions}
There are two different notions of complexity even for the simple binary averaging model. The first is the depth required for identifiability; an odd relation completely controls this threshold. The second is the cost of stable reconstruction at that depth. The isospectral construction of Section \ref{sec:join} shows that even precise adjacency spectra and odd girths together fail to control the relative costs uniformly. In view of \eqref{eq:spec}, this is also a stability obstruction for the finite spectral-mass interpretation, including recovery with uniformly bounded errors.

The exact minima through girth seven and the explicit interval at girth nine lead to the question of identifying all the sharp minima \(C_{2r+1}\), and of characterizing the direction sets which attain them. A second question is to identify finer, computable invariants of the arrangement of directions which actually control optimal recovery cost. Merely enlarging the ambient dimension at fixed girth cannot bypass the bounds of Section \ref{sec:min}; the internal relation structure is essential.

\section*{Acknowledgements}
The authors thank the research assistants used in the development and checking of this work.

\end{document}